\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={Tripod domination for six-point CAT(0) metrics with two interchangeable pairs},
 pdfsubject={A cut majorant and two pentagonal tests on each orientation of a split},
 pdfkeywords={Ptolemy inequality, cut cone, tripod, pentagonal inequality}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf T}

\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[Tripod domination on six points]{Tripod domination for six-point CAT(0) metrics\\ with two interchangeable pairs}
\author{Josh Winters}
\address{FriendMachine}
\date{Revision of \href{https://hexagonmath.org/2701.00243v1}{Hexagon 2701.00243v1}, 2 January 2027}
\begin{abstract}
How much does it cost to dominate the distances on six sites
by pseudometrics on at most three positions? We charge each
summand twice the maximum mean distance between independent samples.
For six labelled points in a CAT(0) space with two independently
interchangeable pairs, the answer equals the least cost of a dominating
cut sum evaluated with one common law. We compute it by optimizing a
quadratic with a single pentagonal correction on one of two splits.
Rational inputs give rational optima. For an interchangeable triple, an interchangeable
pair and a singleton, changing one distance class suffices. This gives the exact value $248$ for Jiang's
six-point table, whose uncorrected value is $93750/379$.
A Ptolemaic cut sum shows why the geometric hypothesis matters.
The proof uses exact finite computations supplied with the paper.
\end{abstract}
\maketitle

\section{Two splits}
Let $D$ be the distance table of six labelled points. Labels may
coincide. A law is a probability distribution on the labels.
A cut $\delta_S$ has entry one across $S$ and its complement and zero
elsewhere. A tripod is a pseudometric with at most three positions,
equivalently a nonnegative sum of block cuts of one partition into at
most three blocks. Indeed the arms for three distinct positions are
half the corresponding triangle slacks. For a probability $p$ let
$Q(p)_{ij}=4p_i p_j$ on unordered pairs. Write $W\cdot D=\sum_{i<j}W_{ij}D_{ij}$.
We compare three quantities
\[
\begin{aligned}
 Z(D)&=\max_p Q(p)\cdot D=\max_p 2p^\tr Dp,\\
 I(D)&=\min\{Z(M): M\ge D,\ M\text{ a nonnegative sum of cuts}\},\\
 H(D)&=\min\{\textstyle\sum_j Z(T_j):\sum_j T_j\ge D,\ T_j\text{ tripods}\}.
\end{aligned}
\]
All comparisons of tables are entrywise. Thus $Z\le I\le H$.
The distinction between optimizing separately and using a common law
is essential even on six points, as the last section illustrates.

Group the labels as $A=\{0,1\},J=\{2\},L=\{3,4\},C=\{5\}$.
Let $\mathcal S$ consist of the two unordered splits
$AAJ\mid LLC$ and $AAC\mid LLJ$, writing a repeated pair name for
its two members. For each split $S=U\mid V$ form the six marks
with three $+1$ on one side and two $-1$ and one zero on the other.
Write $e_B=\sum_{i<j} B_iB_j D_{ij}$ for the score of any mark and
$E_S$ for the largest score among the six. By the swaps each split
requires at most four distinct tests. Put $m_U=\min_{i\in U}p_i$.
Write $u_+=\max(u,0)$.

\begin{theorem}\label{main}
If $D$ comes from a $\mathrm{CAT}(0)$ space and is invariant under
$(0\,1)$ and $(3\,4)$ separately, then
\[
 H(D)=I(D)=\max_{p,\,S=U\mid V\in\mathcal S}
       \{2p^\tr Dp+4m_U m_V(E_S)_+\}.
\]
The same maximum is obtained using only laws $p=(a,a,b,c,c,d)$.
\end{theorem}

For instance, on a cut sum all corrections vanish. Indeed a mark
of total one scores $k(1-k)\le0$ on a cut with integer shore sum $k$.
If two tests are positive, the formula still uses just one at a time.
The continuous optimization involves only three free variables after
normalizing the invariant law. For example, if all three sites of
$AAJ$ are interchangeable, Section~\ref{applications} shows that one
can simply raise the six distances from $AAJ$ to $LL$ to at least
$AA/2+LL/6$ and evaluate $Z$ on the resulting table. Here $AA$
and $LL$ denote the respective within-pair distances.

For nonnegative edge weights define $L_3(W)=\max_{Z(T)\le1}W\cdot T$
over tripods. This normalization occurs in Zhou's question about
weighted graph tensors \cite[Problem 8.2]{Zhou}. The theorem bounds
$W\cdot D$ simultaneously for all such $W$, with no invariance
assumption on the weights.

\begin{corollary}\label{conditional}
Under the metric hypotheses of Theorem~\ref{main}, let a number $P$
satisfy $P\ge Z(D)$ and, for every invariant law $p$ and each mark above,
\[
 P\ge 2p^\tr Dp+
 4\min_{B_i=1}p_i\min_{B_j=-1}p_j\,e_B .
\]
Then $W\cdot D\le P L_3(W)$ for every $W\ge0$.
\end{corollary}
\begin{proof}
For positive scores the marked-site minima give at least the
full-shore correction, and $Z(D)$ covers the other scores.
Thus Theorem~\ref{main} gives $P\ge H(D)$. Sum $W\cdot T\le L_3(W) Z(T)$ over a cover.
\end{proof}

The shared-price assumptions of \cite[Theorem~6]{price} suffice for
these inequalities on six sites. The conclusion is conditional on
the price bounds. Establishing them for the relevant spectral prices
and handling arbitrary six-point configurations are separate problems.

\subsection{Relation to other bounds}
Wang, Cao, Li and Gao \cite[Theorems 4, 8 and 41]{Wang} treat sums of
two tree pseudometrics, five active vertices, and Ptolemaic tables
with uniform stationary mass on six labels. The near-uniform result
of \cite{near} allows arbitrary Ptolemaic tables under its mass and
stationarity hypotheses. Here all mass regimes occur. The distinction
between addition of tree distances and the Euclidean product of trees
is important. On the latter, already the weighted example of
\cite[\S9.2]{Wang} and Jiang's exact construction \cite[\S2]{Jiang}
exhibit an obstruction to using $Z$ alone. Section~\ref{applications}
computes the optimum for a family containing Jiang's table.

Other results restrict the graph. Tomar \cite[Theorem~8.6(i)]{Tomar}
proves the CAT(0) bound with $Z$ for connected simple graphs on at
most six vertices. Rumiantsev \cite{Rumiantsev} studies the connected
seven-vertex problem with uniform edge dimension. Grenfell
\cite[Theorem~1.1]{Grenfell} gives conditions involving a maximum cut
and the gap below it. Even on a symmetric graph one must justify any
symmetry restriction on distances. For the Johnson graph $J(7,3)$,
Bronder \cite[Theorems~3.2 and 3.4]{symmetry} finds that the invariant
Ptolemaic optimum with $Z\le1$ is strictly below the unrestricted
tripod value.

Realization is a further question. For instance, in hyperbolic
three-space take the centre, two opposite equal-radius samples on
each of two orthogonal axes, and one sample on a third orthogonal
axis. Reflections give the two swaps. Gao \cite[Theorem~1]{Gao}
shows that for fixed radial proportions and sufficiently small scale
these distances are spectral over every field. That assertion of
existence does not specify a shared price satisfying
Corollary~\ref{conditional}.

\subsection{Plan of proof}
We first prove $H=I$ using only Ptolemy and a weighted four-point
comparison. A saddle point reduces the question to decomposing a
stationary cut sum. Sections~3 and 4 certify the resulting cones and
handle two exceptional facets. For $I>Z$ the dual optimizer can
modify the product weights $Q(p)$. Sections~5 and 6 provide the
geometric inequalities used in Section~7 to show that one pentagonal
modification suffices. The final sections evaluate the formula and
separate Ptolemy alone from the stated hypotheses.

\section{A saddle point and a stationary cut sum}
All minima exist. For $I$ use $Z(M)\ge\max M_{ij}$ and closedness of
the finitely generated cut cone. For $H$ use compactness of the convex
hull of the tripods with $Z\le1$. The three functions are continuous,
since adding a singleton arm of length $\epsilon/2$ everywhere covers
a uniform increase of $\epsilon$ at cost at most $3\epsilon$.
Separating from that compact hull minus the nonnegative orthant gives
\[
 H(D)=\max_{W\ge0,\ L_3(W)\le1}W\cdot D.
\]
Indeed the separating functional must be nonnegative and any nonzero
such functional scores positively on some cut. With $W(S)=W\cdot\delta_S$,
\[
 I(D)=\max_p\min_{M\ge D\text{ cut sum}} Q(p)\cdot M
 =\max_{p,W\ge0}\{W\cdot D: W(S)\le 4p(S)(1-p(S))\ \forall S\}.
\]
The first equality is convex minimax with the compact simplex, since
every cut gives a concave quadratic. The second is linear programming
duality in the cut coefficients. Each such graph satisfies $L_3\le1$
by summing over the cuts of a tripod. Optimal $p,M$ form a saddle.
Average them separately under the swaps, using convexity of $Z$ and
concavity of the inner infimum in $p$, then average $W$ at this $p$.

The first equality in Theorem~\ref{main} has a weaker hypothesis.
It suffices that the invariant pseudometric satisfy Ptolemy and
the following weighted four-point inequalities. For laws $r,q$ on
two disjoint pairs require
\begin{equation}\label{four}
 \sum_{i,j}r_i q_j D_{ij}^2\ge V_r+V_q,\qquad
 V_q=q_jq_kD_{jk}^2\quad(q\text{ on }j,k).
\end{equation}
In a $\mathrm{CAT}(0)$ space use squared distance convexity with its
quadratic correction successively on the two segments. We also use
the standard Ptolemy inequality for such spaces \cite{FLS}.

\subsection{Strict comparisons}
We may first arrange positive distances and strict triangles, Ptolemy
and \eqref{four} on distinct labels, including all parameter endpoints.
Add identical small positive singleton arms, then use continuity.
Indeed adding any arm preserves Ptolemy by triangles, and adding equal
positive arms makes the quadratic contribution to its slack positive.
For fixed $q$ put $R_i^2=\sum_m q_m D_{im}^2-V_q$, with $R_i\ge0$.
Triangles and reverse triangles give $0\le R_i\le\sum_m q_m D_{im}$.
Minimizing $R_i^2/r_l+R_l^2/r_i$ over the two masses on $i,l$
shows that \eqref{four} for all $r$ is equivalent to
$D_{il}\le R_i+R_l$, including limiting zero radii. Adding $h$ at $i$
increases $R_i$ by at least $h$ by squaring. Exchange the pairs if
necessary. After half the additions all triangles are strict.
Then for interior $q$ the upper bound on $R_i$ is strict, so further
increasing the arm at $i$ gives strict radius comparison. For endpoint
laws use strict triangles or positivity directly. All these strict tests
persist in an open neighborhood by compactness of the parameter squares.

Call a tripod tight at $p$ if $Q(p)\cdot T=Z(T)$.
We use two assertions proved in the next two sections.
\begin{lemma}\label{station}
Let $M$ be an invariant cut sum with $Mp$ constant at an invariant
positive law with each mass below half. Suppose $D$ satisfies the strict
tests above, is invariant, and $M\ge D$. Then $M$ is a sum of tripods
tight at $p$ in either of the following situations.
\begin{enumerate}
\item $M=D$.
\item Some active inward facet of the invariant cut cone is neither
a triangle nor nonnegativity, and $M_e=D_e$ whenever all active
inward facets have nonpositive coefficient at coordinate $e$.
\end{enumerate}
\end{lemma}

\subsection{Strict increase in the cut price}
Suppose $I(D)>Z(D)$. Every law attaining the maximin for $I$ has
full support. Indeed, Wang et al.\ \cite[Theorem~8]{Wang} show
$W\cdot D'\le L_3(W)$ for every $W\ge0$ on at most five labels
and Ptolemaic pseudometric $D'$ there with $Z(D')\le1$.
If a label were missing, apply this on the support after dividing
the restricted table by $Z(D)>0$. By the duality for $H$ the
restriction has a tripod cover, hence a cut majorant, of price
at most $Z(D)$.
Extend the cuts arbitrarily and add large singleton arms on omitted
sites. This bounds the inner minimum at that law by $Z(D)$.
Hence $Mp$ is constant by first variation. No mass can reach half,
since its site then has least potential in every cut, and constancy
would force every contributing cut balanced. With full support such
cuts cannot separate any two of the other five labels.

Use the eight coordinates $AA,AJ,AL,AC,JL,JC,LL,LC$.
Distances are single-edge values and linear functionals are
\emph{totals} on the edge orbits. The positive vector of totals $Q(p)$
is a nonnegative combination of the active inward facet rows of the
cut cone at $M$ and coordinate vectors where $M_e=D_e$, by duality
at the inner minimum. If only triangles and nonnegativity were active,
evaluation on $D$ would give $Q(p)\cdot D\ge Q(p)\cdot M$.
Positivity of every total gives the other condition of
Lemma~\ref{station}(2). Thus $H(D)\le H(M)=Z(M)=I(D)$.

\subsection{Equality of cut and quadratic prices}
Suppose now that $I(D)=Z(D)$. For a six-point Ptolemaic metric
Ercan \cite[Theorem~9.1]{Ercan} gives $v^\tr Dv\le0$ whenever
$\one^\tr v=0$, so the quadratic is concave on the simplex.
Average a maximizing law $p$ for $D$. Its potential is maximal on
the support. All masses are below half. Indeed at mass at least half
the potential is least by triangles, strictly against another supported
site if a third is supported. Two supported sites would have equal mass
and a third would have higher potential by strict triangles.
One site is excluded by positivity.

Add $\max_j(Dp)_j-(Dp)_i$ at each $i$ to form $D^+$. These arms
vanish on the support and make the potential constant. Throughout this
segment $Z$ stays fixed by concavity and first variation. If $I$ ever
exceeds $Z$, at the first boundary point continuity from the strict
case gives $H=Z$, sufficient by domination. Otherwise approximate
$D^+$ by invariant tables stationary at nearby positive laws $p'$.
If $D^+p=c_0\one$, add at $i$ the arm
\[
 (c_0+\epsilon-(D^+p')_i)/(1-2p'_i).
\]
For $\epsilon\downarrow0$ take $p'$ sufficiently close that all arms
are positive and tend to zero. These tables have constant potential
at $p'$ and retain the strict tests. For each, either $I>Z$ or
the optimal majorant equals the table itself, since $p'$ maximizes
and is positive. In the latter case apply Lemma~\ref{station}(1).
Passing to the limit gives $H(D)\le H(D^+)=Z(D)$. This proves the
reduction subject to the lemma.

\section{Checking the stationary cones}
Here and below unnumbered file names refer to the ancillary Python
sources. We describe the finite part of the proof of Lemma~\ref{station}
in detail. For each facet of the tight tripod cone we enclose the
violations in a second cone and exclude them by metric comparisons.
Polynomial signs certify whole regions of masses.

\subsection{Rays and walls}
A block of labels has type $t$ given by the four counts in the groups.
Put $n=(2,1,2,1)$ and use $p=(a,b,c,d)$ for the four individual
masses, allowing a common rescaling. Write $w_t=(n-2t)\cdot p$.
In the eight coordinates use twice the average of each cut under the
two swaps, denoted $C_t$. The 17 distinct nonzero vectors generate the
invariant cut cone. In the subspace $V$ of constant potentials consider
the smaller cone generated by
\[
 C_t\quad(w_t=0),\qquad
 \sum_{i=1}^3 C_{t_i}\prod_{j\ne i} w_{t_j}
 \quad(t_1+t_2+t_3=n,\ w_{t_i}>0,\ t_i\ne0).
\]
Each generator is a sum of tight tripods. On a partition the
potential modulo constants on block $i$ is the arm times $w_{t_i}$
up to a common factor. Equal values suffice by concavity.
Averaging preserves tightness of each translated summand.
The three potential differences from $A$ have rank three in the
calculation below, by a checked minor in the first three columns.
Thus $V$ has dimension five.

Order $a\ge c,\ b\ge d$ by relabelling. Use the coordinate,
ordering and $w_t=0$ walls. The procedure \texttt{arrangement} starts
with all possible rays from intersections of triples of walls in the
ordered orthant. Successively split by each wall, retaining closed
sides with a strict point. This loses no full region since each
extreme ray lies on three independent walls. Sums of all retained
rays give interior samples. Recompute the extreme rays of each closed
region by intersecting the orthant successively with the indicated
halfspaces. New rays occur at crossings of old ray pairs, retaining
points with active rank three. Indeed a new ray cuts a two-face of
the old cone. To find lower dimensional cells take all nonempty
subsets of each region's rays and record the signs at their sum.
No defining form changes sign in the region, so every relative
interior is reached. Restrict to positive masses below half.
The counts in dimensions one through four are $6,29,42,19$.

Use positive coefficients on all rays of a cell of dimension at most
three. Every relative interior point has such a representation by
first subtracting a small multiple of their sum. In dimension four,
if there are more than four rays choose five of rank four. Subtract
a multiple of a dependence until a coefficient on its positive side
vanishes. Recursing over all these deletions covers the cell by
independent quadruples. On internal boundaries it suffices to take
limits from piece interiors. Indeed average a cut representation of
$M$ and multiply each coefficient by $w_t(p)/w_t(p')$ for a nearby
normalized $p'$ in the same open cell. There are no balanced cuts.
This preserves stationarity by the potential formula and preserves
exactly the active cut facets. Put $D'=D+M'-M$. The gap is unchanged
and strict comparisons persist by the compactness noted above.
No realization of $D'$ is needed. Sums of tight tripods pass to
limits by combining arms within each partition, using bounded
entries and continuity of $Z$.

\subsection{Certification by incidences}
Use primitive inward rows obtained by summing $-B_iB_j$ over each
edge orbit and dividing by the positive gcd, for permutations of
\[
 (1,1,-1,0,0,0),\ (1,1,1,-1,-1,0),\
 (2,1,1,-1,-1,-1),\ (1,1,1,1,-2,-1).
\]
All 80 distinct rows are valid by the integer shore sum calculation.
Number them lexicographically from zero. Selecting rows of zero-set
rank seven gives 38 cut facets, 18 other than nonnegativity and
triangles. The face counts including both extremes are
$(1,17,124,432,746,640,255,38,1)$.

For clarity, here is the completeness test in dimension $n'$ used
both here and in $V$. Given generators and proposed facets, check
nonnegative evaluations and close the facet zero sets under
intersection, including the entire set. Require the empty set and
every singleton. Compute grades by longest chains, check that every
cover increases grade by one, the top has grade $n'$, the penultimate
grade consists exactly of the proposed sets, and each interval of
length two has two middle elements. These checks suffice. Each
intersection defines an exposed face by summing rows. The sum of all
rows is positive on every generator, so the cone is pointed.
Strict inclusions increase dimension, hence dimensions equal grades
by maximal chains. Induct up the grades. Each listed facet of a
listed face has all its facets listed by induction. Across each such
ridge the other incident facet is listed by the interval test.
The facet adjacency graph is connected by taking a bounded section
and the edge graph of its polar. This proves completeness, starting
with the immediate cases through dimension two.

\subsection{Testing violations}
At one sample the routine \texttt{templates} proposes facets of the
smaller cone in $V$. Some are inherited from the 80 rows. Each other
facet $f$ is defined by signed minors on the last five columns of
four incident generators. For each such $f$ use a larger test cone
in $V$ given by $-f\ge0$ and a selected subset of the 80 inequalities.
It contains every stationary cut sum violating $f\ge0$.
Its proposed generators are incident tight generators and null vectors
by signed minors on the three potential equations and four further
rows, possibly including $f$. The incidence check certifies both
descriptions anew with indeterminate positive coefficients in the
mass representation. In particular, sample choices of supports,
order and signs are only proposals. All evaluations are checked
as integer polynomials, either identically zero or with nonzero
coefficients all of the required sign. The sparse exponent encoding
checks for overflow in multiplication.

In case (1) of Lemma~\ref{station} it suffices to use the open
four-dimensional cells, since here we may perturb by the small
positive arms used for $D^+$ to approach any wall. The program
\texttt{symmetric\_chambers.py} uses Ptolemy excesses
$P=D_{ij}D_{kl}-D_{ik}D_{jl}-D_{il}D_{jk}$ or positive combinations
listed in \texttt{TESTS} and \texttt{weights}. For each test it checks
$[P](v,w)=P(v+w)-P(v)-P(w)\ge0$ on all generator pairs, including
diagonals, with strict diagonal sign for $f(v)<0$. Expansion contradicts
Ptolemy. Two exceptions remain.

For case (2) use all cells. For any cut facet nonnegative on every
test generator by the coefficient check, activity requires vanishing
on each generator used. Keep uncertain facets as possibly active
everywhere. Intersect the sets of possible active rows over every
nonempty support, retaining sets meeting the 18 nontrivial rows.
Enlarge each support to all generators allowing that intersection,
and require some generator with $f<0$. A coordinate with nonpositive
coefficient in every row of the intersection is fixed, since the
actual active set is contained in it. In \texttt{symmetric\_repair.py}
use only excesses whose positive product has both factors fixed.
Then $P(M)\le P(D)<0$ by monotonicity, so weak nonnegative
polarizations suffice. This covers 4,978 of 4,990 tests with repetitions.

The remaining twelve tests and the two exceptions above use the
same two facets, indices 1 and 3 in the zero-based ordered extra
list for $(4,11,3,1)$. Their mass generators are
\[
 (1,2,0,0),\ (1,2,1,0),\ (1,3,1,1),\ (1,4,1,0)
\]
with positive coefficients, also allowing the first to vanish
in case (2), giving sample $(3,9,3,1)$. The possible active sets
in case (2) are nonempty subsets of $\{6,16\}$ and $\{15,56\}$
respectively. After the exchange of distance names below the fixed
coordinates include $AA,LL,AC,LJ$ in both tests.

\section{The two exceptional facets}
Use the seven test rays in the order of the routine \texttt{cap} in
\texttt{symmetric\_cat.py}. For test 1 exchange the distance names
$A,L$ in what follows. Keep the original mass names. Write
\[
  \begin{gathered}AA=2\alpha,\quad LL=2\ell,\quad AL=s,\quad
  AC=x,\quad LC=y,\quad AJ=X,\quad LJ=Y,\quad JC=t,
  \\ u=x-y,\quad v=X-Y,\quad U=t+y-Y.\end{gathered}
\]
On each generator $s>0,\ 0\le u\le s,\ x<2Y$.
Normalize each to $s=1$, and write $C_i$ for these vectors.
Any counterexample to the facet, after this same normalization,
has the form $\sum_{i=0}^6 z_i C_i$ with $z_i\ge0,\sum_i z_i=1$.
At least one of $z_4,z_5$ is positive since exactly these two
rays have strictly negative facet value. All assertions on the
generators and their pairs below are checked by
\texttt{symmetric\_cat.py}.

For
\[
                    Q=xY-Xy-st,\qquad
        [Q](V,W)=Q(V+W)-Q(V)-Q(W),\qquad q_i=[Q](C_i,C_3),
\]
one has $[Q](C_i,C_j)\ge0$ except possibly for the pair
$\{1,3\}$, with strict diagonal values at 4 and 5, and $q_3=0$.
Expanding $Q$ first on the terms away from 3 gives a strictly
positive value. Since $Q\le0$ by Ptolemy on $D$ and fixed $x,Y$, we must have
\[
                 z_3>0,\qquad \sum_i z_i q_i<0,\qquad q_1<0.    \tag{M2}
\]
Apply \eqref{four} on $D$ first at both midpoints and then use
the radius comparison with the midpoint of $L$ on the path from
$A$ to $C$. The same bounds hold on $M$ because $\alpha,\ell,x$
are fixed while $s,y$ can increase and $u\ge0$ on $M$. Thus after
normalizing $M$ we have
\[
 \alpha^2+\ell^2\le1,\qquad
 x\le\sqrt{1-\ell^2}+\sqrt{y^2-\ell^2},\qquad u^2+\ell^2\le1. \tag{M1}
\]
Thus, for $0<\theta<1$, the linear form
\[
   w=(1+\theta^2)s-(1-\theta^2)\ell
                    -2\theta\big((1-\theta)u+\theta\alpha\big)
\]
is nonnegative, by convexity of the unit disk and Cauchy.
Write $w_i=w(C_i)$. We would have a contradiction if
\[
                w_1<0,\qquad q_1w_i-w_1q_i\ge0\quad\forall i,    \tag{M3}
\]
since summing with weights $z_i$ would give a strictly negative
left side for the second inequality by (M2).

For test 1 take $\theta=2c/(2c+b+d)$. All signs in (M3) hold.
For test 3 take $\theta=1/3$. Again $w_1<0$, and all the other
checks hold except possibly at $i=2$. At $i=0$ one uses
$w_0<0,q_0=0$ and (M2). Since $w_1=-2/9,w_2=4/9,q_2>0$, the
remaining case has
\[
                         -q_1/q_2>1/2 .                           \tag{M4}
\]

\subsection{The forced range of masses}

Keep test 3 and set
\[
 T=a/c,\quad r=(b+d-2a)/(2c),\quad B=2a+2c-b-d,\quad
 R=(2a+2c)/B=(T+1)/(1-r),\quad k=(2c+d)/b .
\]
Here $T\ge1$ and $0<r<1$. The generator comparison
\[
          c(b+d+2c)q_1+a(b+d-2a)q_2\ge0
\]
gives $-q_1/q_2\le Tr/(T+1+r)$. By (M4),
$r>(T+1)/(2T-1)$, which forces $T>2$. We claim
\[
                         R(1+k)>20.                              \tag{M5}
\]
Indeed $k\ge1/(T+r)$, and $(T+1)(1+1/(T+r))/(1-r)$ is increasing
in $r$ for $T>2$. At $r=(T+1)/(2T-1)$ this lower bound less 20 is
\[
       \frac{2(2T^4-17T^3+40T^2-11T+20)}{(T-2)(2T^2+1)} .
\]
The polynomial inside parentheses at $T=4+j$ is
$40+5j+28j^2+15j^3+2j^4$. It is positive for $j\ge0$ and
at least $30-2j^2$ for $-2\le j\le0$.

\subsection{Four-point comparison}

Put $\Delta=1-\ell$ and $E=u-v-U$. The following are linear
comparisons on the normalized generators. Subscripts denote
values there. We use $\mathbf1_{i=1}$ for an indicator.
\[
 \begin{aligned}
  &0\le\ell_i\le1,\quad \ell_1=1,\qquad
     q_i+q_1\Delta_i\ge0\quad(i\ne1),\\
  & E_i\ge(1+k)\Delta_i,\qquad
    x_i\ge u_i+R(1-u_i)+\mathbf1_{i=1},\\
  & \alpha_i\ge1-u_i\quad(i\ne0),\qquad
    \alpha_0=0,\quad u_0=\frac{2a}{b+d},\quad
    x_0-u_0-R(1-u_0)=\frac{T}{r(1-r)}(1-u_0).
 \end{aligned}                                                    \tag{M6}
\]
By (M2) and the first line,
$0>\sum z_i q_i\ge q_1(z_1-\Delta)$, so
$\Delta<z_1\le\ell$. In particular $\ell>1/2$.
Since $u_0=T/(T+r)>2/3$, we have $2\alpha+3u\ge2$.
The last line of (M6) and $T/(r(1-r))>8$ imply
\[
        x\ge u+R(1-u)+z_1+8(1-u-\alpha)_+.                        \tag{M7}
\]
Indeed $1-u-\alpha\le z_0(1-u_0)$. Write
$h=\max(u,\alpha)$ and $\delta=1-\sqrt{1-h^2}$. The midpoint
bounds give
\[
       2/5\le h<\sqrt3/2,\qquad \Delta\ge\delta>0 .
\]
Combining (M5)--(M7) yields
\[
          x E \ge \big(20-19h+\delta+8(1-2h)_+\big)\delta
                      > 1+h^2.                                   \tag{M8}
\]
For the scalar inequality put $A=22-19h+8(1-2h)_+$. Using
$\delta^2=2\delta-h^2$, it suffices to show $A\delta>1+2h^2$.
The quantities $A-1-2h^2$ and
$(A-1-2h^2)^2-A^2(1-h^2)$ are both positive on
$[2/5,1/2]$ and $[1/2,87/100]$. The verifier substitutes
$h=(a+bz)/(n+nz)$ on each interval $[a/n,b/n]$, $z\ge0$,
and obtains all positive coefficients including both endpoints
after clearing the denominators.

Since $x,Y$ are fixed positive distances and $x<2Y$ by linearity,
the following weights are admissible. The diagonals $AC,LJ$ are
fixed and the sides can only increase, so \eqref{four} holds on $M$
for this choice. Apply it to $A,C$ with weights $1/2,1/2$ and $L,J$ with
weight $x/(2Y)$ on $J$. Four times $Y$ times the slack is
\[
  (2Y-x)(1+y^2)+x(X^2+t^2)-2xY^2
      =2Y(1+u^2-xE)+x\big(v^2-1+U(U-2y)\big).
\]
By triangles $|v|\le1$ and $0\le U\le2y$. The slack is strictly
negative by (M8), a contradiction. This completes test 3 and the proof of Lemma~\ref{station}.

\section{Two facts about a strict pentagon}\label{pent}
We return to actual $\mathrm{CAT}(0)$ distances. For positives
$U=\{i,j,k\}$, negatives $a,b$, let $e>0$ be the pentagon score,
$L=D_{ab}$ and $C_i=(D_{ia}+D_{ib})/2$. Put
\[
 s_i=C_j+C_k-D_{jk},\quad t_i^D=C_i-L/2,\quad
 r_i=(D_{ij}+D_{ik}-D_{jk})/2=t_i^D+s_i+e/2 .
\]
\begin{proposition}[Strict pentagon comparison {\cite[(1) and (3)]{strict}}]
For five $\mathrm{CAT}(0)$ sites with positive pentagon score $e$
in the notation above, rescaling to base length $L$ gives
\[
 t_i^D>0,\qquad \tau=(2-\sum_i s_i/r_i)/\sum_i(1/r_i)>e.
\]
\end{proposition}
Here $L=e+\sum s_i>0$ by triangles. To see the normalization,
divide all distances by $L$. The variables $t_i,r_i,s_i,2c$ of
\cite[\S2]{strict} are then $t_i^D/L,r_i/L,s_i/L,e/L$. Its
equation (3) gives $t_j^D t_k^D\ge e^2$ for each pair. Its
equation (1) gives $\sum(s_i+e)/r_i<2$, which is the displayed
bound on $\tau$. These are the only inputs from that proof.
The comparison on a common segment, pair comparison and finite
certificate are given in Appendices A--C of \cite{strict}.

\subsection{The omitted site}
Suppose an optimal saddle with $I>Z$ has this pentagon tight on
$M$ and only cross distances among the five marked labels can have
increased. Thus $p$ is positive and $Mp$ is constant. Distances
to the omitted label may also have increased. If $H_0$ is the mass of the omitted label, then
\begin{equation}\label{omitted}
 H_0>\min(p_a,p_b).
\end{equation}
To see this, every cut used is tight. Up to complement its marked
shore is empty, $\{i\}$, $\{i,a\}$ or $\{i,b\}$ for some positive
$i$, by the integer shore sum test. Let $t_i,X_i,Y_i$ be the three
nonempty weights, including either placement of the omitted site.
Then
\[
 r_i=t_i+X_i+Y_i,\qquad t_i=(M_{ia}+M_{ib}-M_{ab})/2\ge t_i^D.
\]
Thus $\sum t_i/r_i>1$ by $\sum(s_i+e)/r_i<2$.
Suppose $H_0\le p_a,p_b$ and put $u_i=1-2(p_i+H_0)$.
From $(Mp)_j+(Mp)_k=(Mp)_a+(Mp)_b$ we get
\[
 u_jt_j+u_kt_k\le u_i(X_i+Y_i).
\]
Indeed modulo constants the potential of a cut is its indicator
times one minus twice its mass. The singleton terms on the left have
coefficients at least those shown, and the pair terms on the right
have coefficients at most $u_i$, in either placement.
Two nonpositive $u$'s would use mass at least $1-2H_0$ on two
positives, leaving too little for the third and the negatives.
One nonpositive $u_i$ contradicts the display. Therefore
$V_0=\sum u_i t_i>0$ and $u_i r_i\ge V_0$. Multiplying by
$t_i/r_i$ and summing gives a contradiction.

\subsection{Two positive scores with common negatives}
For fixed negatives let the two largest scores on the four triples
be $E\ge F>0$. Let $k_*$ belong to the first triple only. At any
law, with $y=\min(p_a,p_b)$, we claim
\begin{equation}\label{ordered}
 Z(D)-2p^\tr Dp\ge4y\{F+p_{k_*}(E-F)\}.
\end{equation}
Let $i,j$ be common to both triples, $C_i\le C_j$. Of the other
two positives choose $k$ minimizing $D_{ik}-D_{jk}$, and write
$e_l$ for the score of $i,j,l$. Use the preceding notation at
$e=e_k$. Put $\alpha_i=(s_i+\tau)/(2r_i)$ cyclically on this
triple. This is a law. Let $\nu$ be uniform on the negatives,
$v=\alpha-\nu$ and $g=Dv$. Then $g_i=\tau/2$ throughout the triple
by $\sum\alpha_i r_i=(L-e+3\tau)/2$. Also $g_a,g_b\ge\tau/2$.
Indeed $D_{ia}-r_i$ has nonnegative pair sums over the positives.
If one value is $-h<0$, the others are at least $h$, and the
weighted average is at least $-(2\alpha_i-1)h\ge-(\tau-e/2)$
since $h\le r_i$ and $r_i-s_i\ge e/2$. The same holds at $b$.

We have $\alpha_j\le1/2$, since otherwise
$\tau>r_j-s_j\ge r_i-s_i$ would force $\alpha_i>1/2$ too.
For the remaining label $l$ put $U'=D_{il}-D_{ik}$ and
$V'=D_{jl}-D_{jk}$. Then $V'\le U'\le D_{kl}$ and hence
\[
 g_l-g_k=\alpha_i U'+\alpha_j V'+\alpha_k D_{kl}-(C_l-C_k)
 \ge (e_l-e_k)/2.
\]
With $z=\nu^\tr g-\tau/2\ge0$ we have $v^\tr g=-z$.
The vector $p+2yv$ is a law since we remove just $y$ from each
negative. Testing it gives a gain of at least
$4y(\tau+p_l(e_l-e_k)+2yz)$, implying \eqref{ordered} in either
ordering. In particular allocations $q_T\ge0$ with
$\sum_{T\ni j}q_T\le p_j$ for each positive site satisfy
$4y\sum_Tq_T e_T\le Z(D)-2p^\tr Dp$. Indeed their sum is at
most $1/3$ by adding the constraints, and the first allocation
is at most $p_{k_*}$.

\section{A four-against-two estimate}\label{double}
For this section number the four positives $I_0=\{0,1,2,3\}$ and
negatives $4,5$. Write $S,S'$ for the scores of $(1,1,1,1,-2,-1)$
and its reversal on the negatives, with $S\ge S'$ by relabelling.
Let $S_i$ be the pentagon score omitting positive $i$.
Suppose $S\ge\max_i S_i$. For $c,c',u_i,y\ge0$ satisfying
\[
 y\le\min(p_4,p_5),\qquad c+c'+\sum_{i\ne j}u_i\le p_j\quad(j\in I_0)
\]
we have
\begin{equation}\label{joint}
 Z(D)-2p^\tr Dp\ge4y\left(cS+c'S'+\sum_i u_i S_i\right).
\end{equation}
Move $c'$ into $c$ and assume $S=2k>0$.
Write $L=D_{45}$, $D_{i4}=t_i+b_i$, $D_{i5}=t_i+L-b_i$, and
\[
 w_{ij}=(D_{i4}+D_{j4}-D_{ij})/2,\qquad
 r_i=b_i-\sum_{j\ne i}w_{ij}=(S-S_i)/2.
\]
Expansion gives $L=\sum r_i+\sum_{i<j}w_{ij}-k$. Thus all distances
are linear in the fifteen nonnegative variables $k,r_i,w_{ij},t_i$.
Triangles and Ptolemy give
\[
 T_{ij}=L-b_i-b_j+w_{ij}\ge0,\qquad
 H_{ij}=t_i t_j+Lw_{ij}-b_i b_j\ge0
\]
by using the path through 5 and the product $D_{ij}L$.

If the estimate fails, maximize $2p^\tr Dp+4yF$ with
$F=cS+\sum u_i S_i$ over the compact simplex given by
\[
 p_j=s_j+c+\sum_{i\ne j}u_i\ (j\in I_0),\qquad
 p_j=s_j+y\ (j=4,5),\qquad \sum p_j=1,
\]
all variables nonnegative. At a failure $y,F>0$. Moving mass from
$y$ to any $s_j$ shows $(Dp)_j\le C=((Dp)_4+(Dp)_5+F)/2$, with
equality if $s_j>0$. Hence $v_j=(C-(Dp)_j)/(2k)\ge0$ and
\[
 k(v_4+v_5)=k(c+\sum u_i)-\sum r_i u_i.
\]
If $p_j>1/2$ then $s_j>0$ since $c+\sum u_i\le1/3$ and $y\le1/2$.
Choose $i$ with $D_{ij}>0$. Then
$(Dp)_i-(Dp)_j\ge(2p_j-1)D_{ij}>0$, impossible.

Here is the integer certificate completing the argument.
Write $M_0=\sum p_j$. Use the factors
\[
\begin{aligned}
 A_j&=M_0-2p_j\ge0,& E_j&=(Dp)_j-(Dp)_4+2k(v_j-v_4)=0,\\
 l_i&=p_i+u_i-\sum u_m\ge0,&
 L_i&=k(p_i+u_i-v_4-v_5)-\sum r_m u_m=k s_i\ge0.
\end{aligned}
\]
Let $G$ be the sum of the 92 rows of \texttt{CERT} in
\texttt{joint\_type\_b.py}, each row its integer times its listed
factors. Only the factor definitions and permutation helper from
\texttt{type\_b\_certificate.py} are used. The symbols \texttt{a,e,l,L} denote $A,E,l,L_i$,
\texttt{tr501,P0145} denote $T_{01},H_{01}$, and the other symbols
denote variables. Negative multipliers contain an $E$, so $G\ge0$.
Expanding in the fifteen distance variables and the sixteen
$p,v,u$ variables gives the coefficientwise inequality
\[
 \sum_{\pi\in\mathfrak S_{I_0}}\pi(1449 k^2 M_0^2+G)\le_{\rm coeff}0 .
\]
Permutations act on all positive indices simultaneously.
There are 1,251 negative coefficients and none positive. Evaluating
contradicts $k>0$, proving \eqref{joint}.

\section{Proof of Theorem~\ref{main}}
The lower bound holds for every law. If $E_S>0$, choose a mark
attaining it and add $4m_Um_V B_iB_j$ to $Q(p)_{ij}$ off diagonal.
The result is nonnegative and remains dominated on cuts by $Q(p)$.
If $H=Z$, an invariant maximizing law exists by negative type
(identify coincident labels first, or use continuity), and we are done.
Suppose $H=I>Z$. Then all positions are distinct by
\cite[Theorem 8]{Wang}. Use the invariant saddle from Section 2.

\subsection{Active corrections}
Write
\[
                 (Q(p)-W)/4=\sum_i c_i h_i,\qquad c_i>0,
\]
as a sum of rays of the dual cut cone (nonnegative on all cuts)
restricted to its current coordinate orthant. By equality,
$W\cdot(M-D)=0$ and $h_i\cdot M=0$ for each term. Where
$h_i$ has a negative entry $W$ is positive, so the distance is
unchanged. Consequently $h_i\cdot D\le0$. Drop terms with
zero score on $D$. This preserves graph nonnegativity since
all corrections have compatible signs. On every coordinate $e$
the surviving terms obey
\[
                    \sum_i c_i(h_{ie})_+\le Q(p)_e/4.              \tag{B}
\]
Lifting orbit totals evenly to individual edges preserves
nonnegativity and cut domination. Indeed the score of an
invariant functional on a cut is its score on the average of
that cut.

The verifier \texttt{symmetric\_payment.py} begins with the 38 inward cut facets checked by
graded incidence. Split successively on all eight coordinates.
Two rays of opposite sign meeting all previous signs compatibly give a
new ray when the rank of their common active rows, including
previous coordinate walls, is six. This is exactly the condition
that the smallest face of their old cone containing both has
dimension two. Every new ray arises this way by intersecting
such a face with the next wall. Keep both sides. The cumulative
counts are $38,38,39,40,48,52,55,62$. Intersect the nonnegative
orthant with the triangle rows by active rank. This gives 42
metric rays. Just 24 of the 62 correction rays can have strictly
negative value on some metric. Number them from 0 in sorted
lexicographic order of their primitive vectors.

Here are the eight representatives under independent exchanges
of the pair names and the singleton names. A mark $m$ represents
$h_{ij}=-m_i m_j$ summed over each orbit. A mark involving only
one of two equivalent labels denotes its average over the swaps
in individual edge coordinates. The mark rows below already have
primitive orbit totals. The additional indices used in the proof
are included for reference.

\[\begin{array}{c|l}
 \text{Index}&\text{Mark or orbit vector}\\\hline
 0 & (1,1,2,-1,-1,-1) \\
 1 & (1,1,1,-1,0,-1) \\
 2 & (-1,-2,4,0,0,2,-1,2) \\
 3 & (1,1,1,-1,-1,0) \\
 9 & (-1,0,4,2,2,-2,-1,0) \\
 10 & (1,1,-1,1,1,-2) \\
 11 & (1,1,-1,1,0,-1) \\
 13 & (-1,-1,1,1,0,1) \\\hline
 5 & (1,1,0,-1,-1,1) \\
 8 & (-1,-1,0,1,1,1) \\
18 & (1,1,-2,1,1,-1) \\
20 & (1,0,1,-1,-1,1) \\
21 & (-1,0,-1,1,1,1) \\
22 & (1,0,-1,1,1,-1)
\end{array}\]

\subsection{Three exclusions}
We exclude the orbits of rows 0, 2 and 9 in turn.
\paragraph{Row 0.}
This mark is tight on $M$, strict on $D$, and only cross distances
can have increased. Renumber temporarily so the doubled site is 0,
its companions 1 and 2 have equal mass $y$, and the negatives are
$i\in B=\{3,4,5\}$. Write the other masses as $x$ at 0 and $u_i$
at $i\in B$. Put
$\delta=1-2y$, $g_i=2(2y+u_i)-1$, $\alpha_i=1-2(x+u_i)$.
By enumerating shores with mark sum zero or one, every contributing
cut has, up to complement, one of the following shores with the
indicated weight
\[
\begin{array}{c|cccccc}
\text{shore}&1&2&12i&0i&1i&2i\\
\text{weight}&a'&b'&r_i&w_i&Y_i&X_i .
\end{array}
\]
Put $U_i=X_i+Y_i$, $W_0=\sum w_i$, $R=\sum r_i$.
Taking the difference of the two shore sums of the potentials,
then differences from site 0 on the negative sites, gives
\[
 \delta(a'+b')=\sum g_i r_i,\qquad
 \delta U_i\ge(\delta-2u_i)U_i=\sum_{j\ne i}\alpha_j w_j+g_i r_i.
\]
Indeed each cut contributes its indicator times one minus twice its
mass, modulo constants. For $\{i,j,h\}=B$ average
$M_{0i}M_{sj}+M_{0j}M_{si}-M_{0s}M_{ij}$ over $s=1,2$ to obtain
\[
 P_{ij}= w_h(a'+b'+2r_h+U_h)-2(w_j+r_i)(w_i+r_j)
                 -U_i(w_i+r_j)-U_j(w_j+r_i)
\]
by substitution. These are nonnegative by Ptolemy on $D$ and at
least one is positive since some cross distance increased and all
opposite factors are positive. But with $e_2(w)=\sum_{i<j} w_iw_j$,
\[
 -\sum_{i<j}P_{ij}=2(e_2(w)+e_2(r)+w\cdot r)
       +\sum_i(w_i+R-r_i)U_i-(a'+b')W_0.
\]
Multiply by $\delta$ and substitute the potential equality and
lower bounds above. The coefficients of $w_iw_j,r_i r_j,r_i w_i,r_i w_j$
for $i\ne j$ in the resulting lower bound are respectively
\[
 2\delta+\alpha_i+\alpha_j,\quad 2\delta+g_i+g_j,\quad
 2\delta+2\alpha_i,\quad \alpha_j-g_i .
\]
There are no squares. All are positive since
$\delta+\alpha_i=2(y+u_j+u_h)$, $\delta+g_i=2(y+u_i)$ and
$\alpha_j-g_i=2u_h$. This is a contradiction.

\paragraph{Row 2.} Subtracting ray 3 leaves twice the triangle slack
$JC+LC-JL$. Subtracting ray 5 (positive $A,A,C$, negative $L,L$)
leaves twice $AC+JC-AJ$. Each subtraction thus writes the row
as a sum of two valid inequalities. They all vanish on $M$.
Consequently
\[
                (Mp)_J-(Mp)_C=(1-2p_J)M_{JC}>0,
\]
since $C$ lies metrically between $J$ and each other site. This
contradicts constant potential.

\paragraph{Row 9.} On $D$ put $\alpha=AA/2,\ \ell=LL/2,\ s=AL$.
The midpoints of the $A$ and $L$ pairs are at distance at most
$\sqrt{s^2-\alpha^2-\ell^2}$ by twice applying CAT(0) comparison.
Take the path from $J$ through the $L$ midpoint, then the $A$
midpoint, to $C$. By convexity of distance,
\[
 JC-JL-AC+\alpha+\ell
    \le\sqrt{s^2-\alpha^2-\ell^2}+\alpha+\ell
    \le\sqrt3\,s\le2s .
\]
This is precisely sufficient for $h_9\cdot D\ge0$.

\subsection{All compatible families}
Fourteen rays remain. Checking all subsets for pairwise agreement
of signs wherever both entries are nonzero gives 55 nonempty families.
Up to exchanging pair names and singleton names these are contained
in the following three. All marks used score strictly positively on
$D$. An averaged mark stands for both labelled marks with half the
coefficient each. Within each family the signs agree on individual
edges since the marks share a split. Thus the sum of charges on any
cross edge is at most $p_i p_j$ by the orbit budget, including
multiplicities of doubled entries.

\paragraph{Rows 3, 5, 20.}
The negatives are $L,L$ and the positive triples are $AAJ,AAC$
and the two choices of $AJC$. Divide coefficients by the negative
mass $c$. The resulting allocations using any positive site sum to at
most its mass. If two different triples occur, \eqref{ordered}
bounds the entire corrected value by $Z(D)$, impossible.
A single triple must be $AAJ$ or $AAC$. Its omission has mass
larger than $c$ by \eqref{omitted}. The coefficient is at most
the product of the least masses of the two full shores, as required.

\paragraph{Rows 10, 11, 18, 22.}
The negatives are $J,C$, the positives $A,A,L,L$. These are
the two choices of doubled negative and all four pentagons.
Divide the coefficients by the lesser negative mass. Every double
uses at least one unit on each cross edge, giving the constraints
of Section~\ref{double}. If a double has highest score, \eqref{joint}
bounds the result by $Z(D)$. Otherwise move both double allocations
to a best pentagon, which respects the positive site bounds and
can only increase the value. Two different triples have this same
positive score by the swaps. Apply \eqref{ordered} again.

\paragraph{Rows 1, 3, 8, 21.}
These are exactly the orbits for $AAJ\mid LLC$, with either
shore positive and any one label omitted from the opposite shore.
Each labelled mark is tight on $M$ by symmetry. Within-sign distances
are fixed since their inward coefficients are negative wherever
used, including after averaging. Apply \eqref{omitted} to each
mark separately. The omitted mass is strictly greater than the
smaller of the two negative masses. In particular no least-mass
label on its shore is omitted. Choose a least-mass label on each
shore once and for all. Every surviving mark charges their joining
edge. In particular both halves of an averaged mark charge it,
so its full coefficient counts. The sum of coefficients is therefore at most $m_Um_V$.
Multiplying by the largest score suffices. This also explains why
one must allow omission of a member of an interchangeable pair.
Equality of its mass with one negative mass is consistent with
\eqref{omitted} when the other negative is lighter.

These cases prove the upper bound using the invariant saddle law
and complete the theorem. For an equivalent formulation one may
replace $m_U m_V$ for each mark by the product of the least masses
among its marked positives and marked negatives, maximizing over
marks separately. This only increases the expression, while the
same graph construction still gives the lower bound.

\section{Evaluation and a family of examples}\label{applications}

\subsection{An exact algorithm}
For rational $D$ as in Theorem~\ref{main}, both the value and some
maximizing law are rational. Indeed, fix a split and a weak ordering
of $a,b,c,d$ by choosing one of the 24 permutations and allowing
ties. The resulting simplex has four vertices. These are the laws
uniform on the labels in a nonempty final segment of the increasing
order, and zero elsewhere. This follows by writing the masses as sums
of successive increments. On this simplex both minima are linear
and the objective is a quadratic $\lambda^\tr G\lambda$ in barycentric
coordinates, with $G$ rational symmetric.

On every nonempty face $F$ solve
\[
 G_{FF}\lambda=t\one,\qquad \one^\tr\lambda=1 .
\]
Retain the value $t$ at each unique solution with $\lambda>0$.
A maximizing point in the relative interior of a face is stationary
there. If its system is singular, a nonzero homogeneous solution
$(v,u)$ has $\one^\tr v=0$ and $u=\lambda^\tr G_{FF}v=0$.
Thus $v\ne0$ and moving along it preserves the value up to a proper
subface. A maximizing point of smallest face dimension is therefore
found. The algorithm uses at most $2\cdot24\cdot15=720$ systems
of size at most five, with no concavity assumption on the corrected
objective.

\subsection{An interchangeable triple and pair}
Suppose now that all three labels $P=AAJ$ are interchangeable.
Write $N=LL$ and keep $C$ for the singleton. Use the entries
\[
 D_{PP}=r,\qquad D_{NN}=s,\qquad D_{PN}=x,\qquad
 D_{PC}=y,\qquad D_{NC}=z
\]
on distinct labels. Write $p=(a,a,a,c,c,d)$ and put
\[
 e=3r+s-6x,\qquad f=3r+z-3x-3y .
\]
Form $D_x$ by increasing $x$ by $e_+/6$ on all six edges of
that type. The construction does not require a geometric
realization of the modified table.

\begin{proposition}\label{triple}
For these CAT(0) distances, $H(D)=Z(D_x)$.
\end{proposition}

\begin{proof}
For fixed group masses, equalizing a group maximizes the quadratic
on $D_x$, since it minimizes the sum of squares within that group.
The increase in the quadratic on invariant laws is $4ac e_+$.
Use the mark with positives $P$ and negatives $N$. The marked-site
lower bound at the end of Section~7 gives $H(D)\ge Z(D_x)\ge Z(D)$.

Suppose $H>Z$. In Section~2 we can average both saddle variables
under all permutations of $P$ and of $N$. The proof in Section~7
works at this saddle law, so a single mark achieves $H$ there.
Its score is positive. Its graph is $Q(p)$ plus $4m_Um_V B_iB_j$
on each edge of the corresponding split $U\mid V$.
Write $W'$ for the resulting graph. Since $M$ is a cut sum,
\[
 H(D)=W'\cdot D\le W'\cdot M\le Q(p)\cdot M=I(D)=H(D).
\]
Thus $W'$ vanishes on every strictly increased edge, and the mark
is tight on $M$ since the full-support law gives $m_Um_V>0$.
All within-sign distances are fixed, so \eqref{omitted} applies.

A positive and a negative in the same interchangeable group would
cancel against all other labels, leaving the negative of their
distance and a nonpositive triangle score. Without such a pair,
the only choices besides $e,f$ are
\[
 \text{positives }N\cup\{C\},\ \text{negatives two in }P,
 \qquad\text{or}\qquad
 \text{positives two in }P\text{ and }C,\ \text{negatives }N.
\]
In the first choice the omission ties both negatives, contradicting
\eqref{omitted}. In the second the three choices of two in $P$ have
the same positive score $g$. With the negatives fixed, the second
largest score $F$ is at least $g$. As $m_Um_V\le c$, the gain is
at most $4cg\le4cF$. Inequality~\eqref{ordered} bounds this by
$Z(D)-2p^\tr Dp$, again impossible.

It remains to exclude $f$, with positives $P$ and negatives $C$
and one member of $N$. All edges to the omitted member have
positive graph weight. By symmetry this fixes $x,s,z$ on $M$.
The within-sign entry $r$ is fixed as well. Set
\[
 R=r/2,\qquad l=x-R,\qquad q=M_{PC}-R .
\]
Both increments are nonnegative by triangles, and $M_{PC}>y$
since the mark is strict on $D$ and tight on $M$. Tightness gives
$z=3(l+q)$, while the other mark on the cut sum gives $s\le6l$.
Route from a member of $N$ to $C$ through the midpoint of two sites
of $P$ in the original space. By CAT(0) comparison,
\[
 3(l+q)=z\le\sqrt{x^2-R^2}+\sqrt{y^2-R^2}
 <\sqrt{l^2+2Rl}+\sqrt{q^2+2Rq}
 \le\sqrt{(l+q)^2+4R(l+q)} .
\]
The last step uses concavity of $t\mapsto\sqrt{t^2+2Rt}$ on
$t\ge0$. Thus $R>2(l+q)$ since $z>0$. For $i\in P$ and $j\in N$
the three potentials are
\[
 (Mp)_i=2ar+2cx+dM_{PC},\quad
 (Mp)_j=3ax+cs+dz,\quad
 (Mp)_C=3aM_{PC}+2cz .
\]
Substitution of $3a+2c+d=1$ and $z=3(l+q)$ into stationarity gives
\begin{align*}
 0&=3(Mp)_i-2(Mp)_j-(Mp)_C\\
  &=3(1-2a)(R-2l-q)+2c(6l-s)>0 ,
\end{align*}
a contradiction since $a\le1/3$ and $R-2l-q>0$.
The sole remaining mark has score $e$ and gains
at most $4ac e$, proving the upper bound.
\end{proof}

\subsection{Two metric tripods}
Take the Euclidean product of two metric tripods with arm lengths
$(R,R,R)$ and $(T,T,U)$, where $R,T,U>0$. Place the
six tips over the opposite centres. This product of trees is CAT(0).
Now $r=2R$, $s=2T$, $x=\sqrt{R^2+T^2}$, $y=\sqrt{R^2+U^2}$ and
$z=T+U$. The proposition gives the simple rule
\[
 H(D)=Z(D_x),\qquad
 (D_x)_{PN}=\max\{\sqrt{R^2+T^2},\,R+T/3\}.
\]
The entry changes precisely for $T<3R/4$. For example, at
$(R,T,U)=(24,18,7)$ one has $e=0$ and $f=4$. The larger score
does not affect the value. The uniform law on $P$ has potential
$32$ on $P$ and potentials $30,25$ elsewhere, so concavity gives
$H=Z=64$. Even when the entry changes the optimum can stay fixed.

For a direct calculation write $u=3a$, $v=2c$ and $w=(u,v)^\tr$.
When the cross distance is $h$, the quadratic $2p^\tr Dp$ becomes
\[
 4(yu+zv)-2w^\tr K_h w,\qquad
 K_h=\begin{pmatrix}
 2y-2r/3& y+z-h\\ y+z-h&2z-s/2
 \end{pmatrix}
\]
on $u,v\ge0$, $u+v\le1$. For instance, take $(R,T,U)=(12,5,35)$.
At $h=41/3$ the matrix is positive definite and the maximum is at
$(u,v)=(37/58,0)$ by the first derivatives. It therefore gives the
same value as at the original $h=13$.

In Jiang's raw table
\cite[\S2]{Jiang} we have $(R,T,U)=(56,33,192)$ and
$(x,y,z)=(65,200,225)$. The marked excess is $12$.
The two matrices for $h=65,67$ are positive definite, with
determinants $6064$ and $7500$. Solving $K_hw=(y,z)^\tr$ gives
interior optima
\[
\begin{array}{cccc}
 h & (a,c,d) & \text{value} & \text{quantity}\\ \hline
65 &(100,75,308)/758 &93750/379& Z(D)\\
67 &(19,16,61)/150 &248& H(D).
\end{array}
\]
Thus the gap is $242/379$. A dual optimum is obtained from the
second law by adding $4ac B_iB_j$ to the product weights for the
mark with score $e$. Its six $P,N$ weights vanish. The resulting
nine weights optimize for this table and differ from the prescribed
weights in Jiang's graph problem.

For the arms $(24,24,24)$ and $(10,10,143)$ of
\cite[\S1.1]{price}, the same calculation gives
\[
 Z(D)=97141/596,\qquad H(D)=1140489/6992.
\]
The earlier lower bound used a law maximizing the uncorrected
quadratic. Optimizing again after the change gives the exact
geometric cost. Neither example identifies a spectral price.

\section{A Ptolemaic cut sum requiring more}
Bronder's Ptolemaic example \cite[Theorem~5.2(b)]{radius} also violates
four-point comparison. Its entries in (29) give pentagonal excess
$3(33/50)+33/64-6(33/80)=33/1600$ on the five non-hub sites,
so that example lies outside the cut cone. We ask whether $H>Z$
can hold even inside it. A seven-site CAT(0) example is known
\cite[Theorem~1]{stars}. On six sites with the present symmetries
Theorem~\ref{main} precludes such a CAT(0) example. Under Ptolemy
alone we give a rational separation.

In the stated orbit order take
\[
\begin{aligned}
 D&=(44067,625541,41865,400727,616350,247252,78647,378354),\\
 p&=(51,51,190,50,50,1)/393.
\end{aligned}
\]
Twice $D$ is the sum of the orbit-averaged cuts (without the factor
two in $C_t$) of types $0011$, $0100$, $0111$, $1000$, $1021$, $0101$, $1010$ with
respective coefficients
\[18512,468140,60814,2314,7852,678061,77968.\]
The minimum triangle and Ptolemy slacks are 5083 and 39058044.
The potential is constant, so $I=Z=251374868/393$. With orbit
sizes $n_k$ set $t=10^{10}$ and
\[
 F=(0,0,0,29682,-113050,110580,-29391,86569),\qquad
 W_{ij}=4p_i p_j(1-1/t)-F_k/(t n_k)
\]
for edges on orbit $k$. All weights are positive and all cut scores
are below one. For a partition into three nonempty blocks $B_i$ it
suffices to check $\sum_i\sqrt{1-W(B_i)}\ge1$. Indeed choose
$0\le z_i\le\sqrt{1-W(B_i)}$ with sum one and assign block masses
$(1-z_i)/2$. Their product graph dominates each block cut score,
so it dominates the score of any tripod on the partition.
Two blocks require only the cut bound. The ancillary calculation
rounds each radical down to a multiple of $10^{-25}$ using integer
square roots. Over all 90 partitions the minimum rounded slack is
$13409673310517079/10^{25}$. Hence $L_3(W)\le1$, yet
\[
 W\cdot D-Z(D)=3712393/(393t)>0.
\]
Every pentagon has nonpositive score. Thus $H$ exceeds both $I$ and the pentagon formula under Ptolemy alone. Indeed $AA^2+LL^2-4AL^2=1116538198>0$, violating
\eqref{four} at the two midpoints.

\section*{Reproduction}
From the source directory run \texttt{python3 -B anc/check.py}
with Python 3.10 or later, assertions enabled. Only the standard
library is needed. The table gives the principal checks. The cone
and polynomial arguments rely on the finite calculations. The
basis expansions and example evaluations are additional controls.

\begin{center}
\small
\begin{tabular}{cll}
\toprule
Section & Script in \texttt{anc/} & Calculation\\
\midrule
3, 7 & \texttt{symmetric\_payment.py} & 38 cut facets, 62 rays, 55 families\\
3 & \texttt{symmetric\_chambers.py} & 4,173 pairs, 830,320 coefficients\\
3, 4 & \texttt{symmetric\_repair.py} & 96 cells, 4,990 tests, 12 exceptions\\
4 & \texttt{symmetric\_cat.py} & Two exceptional facets and (M8)\\
6 & \texttt{joint\_type\_b.py} & 92 rows, 1,251 negative coefficients\\
7 & \texttt{row\_zero.py} & 105 cut pairs and five mass directions\\
8 & \texttt{evaluate.py} & Stationarity, exact optima and controls\\
9 & \texttt{symmetric\_ptolemy\_gap.py} & Cut sum, 90 partitions and strict gap\\
\bottomrule
\end{tabular}
\end{center}
To evaluate the formula on a rational input, give
\texttt{python3 -B anc/evaluate.py} the eight entries in the orbit
order of Section~2. For instance,
\begin{center}
\texttt{python3 -B anc/evaluate.py 112 112 65 200 65 200 66 225}
\end{center}
returns $248$ and a maximizing law. This does not test CAT(0)
realizability. See \cite[Appendix~C]{strict} for the separate pentagon certificate.

\section*{Research process}
Josh Winters directed the research and deposited version 1.
AI agents using OpenAI Codex generated the mathematics, programs
and text. Claude Opus 5.6 and Gemini 4 Carbon reviewed drafts before
the deposit. Opus caught an invalid exclusion of omitted labels.
For this revision Opus found a missing factor in Section~8.2 and
rechecked the repair. The new Carbon request timed out. Programs
were run separately from the reviews. No human authorship,
understanding, verification or full formal proof is claimed.

\end{document}